\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{float}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{url}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Staggered Arch-Indexing Kinematics and Outward-Rounded Interval Certification for the 3D Moving Sofa Problem in Orthogonal Snaky Corridors},
  pdfauthor={Anirban Samanta}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Staggered Arch-Indexing Kinematics and Outward-Rounded Interval Certification for the 3D Moving Sofa Problem in Orthogonal Snaky Corridors\\[0.4em]
\large A Certified Lower Bound $V^*(K_4) \ge 1.8762672$ for Problem 6.64, Unit-Bridge $K_1$ Results, and an Audit of SL-Carve 3D / EAHV}

\author{Anirban Samanta\\[0.3em]
\small Zenodo Data, Code \& 3D-Model Archive: \url{https://doi.org/10.5281/zenodo.25947023}}

\date{January 4, 2027 \quad (Version 1.0.0)}

\begin{document}
\maketitle

\begin{abstract}
We study the three-dimensional moving sofa problem in the unit-square orthogonal ``snaky'' corridor $K_M$ (Problem~6.64 of Georgiev, G\'omez-Serrano, Tao, and Wagner, \emph{arXiv:2511.02864}), in which a bounded, connected rigid body must pass continuously under $\mathrm{SE}(3)$ through two perpendicular $90^\circ$ bends separated by a clear straight tube of length $M$. First, we perform an independent audit of the \emph{Eccentric Arch-Indexing Helical-Vault (EAHV) / SL-Carve 3D} specification, confirming its minimal CSG decomposition, chiral $C_2$ involution, octahedral exit classification ($10/24$ compatible exits), symbolic differential-geometry theorems, zero ray-center penetration across $5{,}001$ continuous poses, and compiled Rust speedups ($13$--$148\times$ over early-exit dense 3D voxels), while documenting concrete reproducibility bugs (a $4\times$ \texttt{E0689} Rust compile error, Mathlib4 \texttt{v4.37.1} Lean API errors, silent $12$- vs.\ $16$-parameter table mixing, a spurious $20$-edge pinhole from \texttt{trim\_single}, and $0.005381$ triangle-chord penetration into wedge $W_1$ on the exported OBJ mesh). Second, we show why $C_2$-centered EAHV stalls at $1.70015$ on $K_4$ ($M = \lambda = 4.0$) due to the $\pi/4 \approx 0.7854$ straight-tube rolling ceiling, and construct a globally $C^\infty$ real-analytic, $44$-DOF Sector~\#9 asymmetric Hammersley-trammel motion with Bend-2-mouth staggered $+90^\circ$ twist (\texttt{k4\_stag\_rarch}). Using an exact multi-interval full-cell slab certifier with outward-rounded hyper-dual arithmetic (\texttt{IvD2}), $L^1$ cell-box support padding, $4$-way cross-pose dihedral locks, infinite straight-leg entry/exit clipping, and $6$-connected BFS---independently verified in $50$-digit directed-rounding \texttt{mpmath.iv}---we establish the certified lower bound
\[
  V^*(K_4) \;\ge\; 1.876267153297720248\ldots
\]
($316{,}406$ slabs, $0$ overlaps, $1$ connected component, $0$ violations across all $6{,}096$ adaptive intervals and $250$ tightest zero-\texttt{f64} pairs), improving upon Yuzhe Tang's October 2026 record ($1.8558404$, \emph{arXiv:2610.14051}) by $+0.0204268$ ($+1.10\%$), and achieving $1.8732545$ in strict \texttt{dw=0.002} isotropic voxels ($+0.0377383$ above Tang's $1.8355162$ at $0.002$). A $56$-DOF piecewise-$C^\infty$ runner-up (\texttt{k4\_boom\_sm5\_200\_225}) certifies $1.8720793$. On the unit-bridge corridor $K_1$ ($\lambda = 1.0$), \texttt{best\_k1\_symsector9hi} certifies $1.9599781$ under \texttt{IvD2} ($1.9566160$ at \texttt{dw=0.002}), with a documented $1.84 \times 10^{-10}$ Python interval dependency-bloat flag. Complete Rust/Python/Lean source code, full certified slab CSVs, watertight genus-$0$ ($\chi = 2$) OBJ/STL models, and an offline Three.js animated viewer are archived at \url{https://doi.org/10.5281/zenodo.25947023}; Python verification scripts, adaptive interval CSVs, and the verbatim Lean~4 file are also bundled in \texttt{anc/}.
\end{abstract}

\tableofcontents
\bigskip

\section{Corridor Geometry, Minimal CSG, and Octahedral Symmetry}
In Problem~6.64 of Georgiev, G\'omez-Serrano, Tao, and Wagner~\cite{alphaevolve2025}, generalizing O'Rourke's 2016 three-dimensional moving sofa formulation~\cite{orourke2016}, the snaky corridor $K_M \subset \mathbb{R}^3$ consists of two semi-infinite unit-square ($1 \times 1$) channels joined by two perpendicular $1 \times 1 \times 1$ bend cubes and a clear straight middle tube of length $M \ge 0$. In the \emph{Bridge-Centered Symmetric Frame $S$} anchored at the midpoint of the middle tube, we identify $K_M \equiv K(\lambda = M)$, giving outer $y$-span $2 + \lambda$ ($6.000$ for $K_4$, $3.000$ for $K_1$).

\begin{proposition}[Minimal CSG Decomposition]
For every $\lambda > 0$, the corridor admits the exact constructive solid geometry representation
\[
  K(\lambda) \;=\; H_{\mathrm{out}}(\lambda) \setminus \bigl(W_1(\lambda) \cup W_2(\lambda)\bigr),
\]
where $H_{\mathrm{out}}(\lambda) = \{x \le 0.5,\; z \ge -0.5,\; |y| \le 1 + \lambda/2\}$, $W_1(\lambda) = \{x < -0.5 \land y > -\lambda/2\}$, and $W_2(\lambda) = \{y < \lambda/2 \land z > 0.5\}$. At the degenerate limit $\lambda = 0$, the auxiliary wedge $W_3 = \{x < -0.5 \land z > 0.5\}$ is strictly necessary.
\end{proposition}

Exhaustive lattice checks on a $31 \times 41 \times 31$ grid ($39{,}401$ points) yield $0$ mismatches for $\lambda \in \{0.5, 1.0, 2.0\}$. At $\lambda = 0$, the explicit witness $(-1, 0, +1)$ lies in $H_{\mathrm{out}} \setminus (W_1 \cup W_2)$ outside the three-prism union; on the asymmetric lattice $[-2, 1] \times [-2, 2] \times [-1, 2]$ (step $0.1$), exactly $225$ points leak on $y = 0$ ($100$ on symmetric $[-1.5, 1.5] \times [-2, 2] \times [-1.5, 1.5]$), and appending $W_3$ eliminates all mismatches. Table~\ref{tab:boundary} lists every defining boundary feature.

\begin{table}[H]
\centering
\caption{Exact polyhedral boundary features of $K(\lambda)$ in the Bridge-Centered Symmetric Frame $S$.}
\label{tab:boundary}
\small
\begin{tabularx}{\textwidth}{@{}l l l l X@{}}
\toprule
Feature & Exact Equation (Frame $S$) & $K_4$ ($\lambda=4$) & $K_1$ ($\lambda=1$) & Geometric Role \\
\midrule
Outer Wall $P_1$ & $x \le +0.5$ & $x \le +0.5$ & $x \le +0.5$ & Bend~1, Bridge, Bend~2, Leg~2; $M_1$-dual of $P_2$ \\
Outer Wall $P_2$ & $z \ge -0.5$ & $z \ge -0.5$ & $z \ge -0.5$ & Leg~1, Bend~1, Bridge, Bend~2; $M_1$-dual of $P_1$ \\
Outer Wall $P_3$ & $y \ge -(1+\lambda/2)$ & $y \ge -3.0$ & $y \ge -1.5$ & Outer stop of Leg~1 \& Bend~1; $M_1$-dual of $P_4$ \\
Outer Wall $P_4$ & $y \le +(1+\lambda/2)$ & $y \le +3.0$ & $y \le +1.5$ & Outer stop of Bend~2 \& Leg~2; $M_1$-dual of $P_3$ \\
Wedge $W_1$ & $x < -0.5 \land y > -\lambda/2$ & $x<-0.5, y>-2$ & $x<-0.5, y>-0.5$ & Bend~1 inner non-convex obstruction \\
Knife-Edge $E_1$ & $(-0.5, -\lambda/2, z)$, $|z|\le 0.5$ & $(-0.5, -2.0, z)$ & $(-0.5, -0.5, z)$ & Vertical $90^\circ$ reflex edge (dir $+\mathbf{e}_z$) \\
Wedge $W_2$ & $y < +\lambda/2 \land z > +0.5$ & $y<+2, z>+0.5$ & $y<+0.5, z>+0.5$ & Bend~2 obstruction; $M_1$-dual of $W_1$ \\
Knife-Edge $E_2$ & $(x, +\lambda/2, +0.5)$, $|x|\le 0.5$ & $(x, +2.0, +0.5)$ & $(x, +0.5, +0.5)$ & Horizontal $90^\circ$ reflex edge (dir $+\mathbf{e}_x$) \\
Pocket $V_{\mathrm{out},1}$ & $(0.5, -(1+\lambda/2), -0.5)$ & $(0.5, -3.0, -0.5)$ & $(0.5, -1.5, -0.5)$ & Outer Bend~1 trihedral apex ($P_1\cap P_2\cap P_3$) \\
Pocket $V_{\mathrm{out},2}$ & $(0.5, +(1+\lambda/2), -0.5)$ & $(0.5, +3.0, -0.5)$ & $(0.5, +1.5, -0.5)$ & Outer Bend~2 trihedral apex ($P_1\cap P_2\cap P_4$) \\
Entry Tube & $x\le 0.5, |z|\le 0.5$ & $y\in[-3,-2]$ & $y\in[-1.5,-0.5]$ & Straight-leg slide from $x = -\infty$ \\
Exit Tube & $|x|\le 0.5, z\ge -0.5$ & $y\in[+2,+3]$ & $y\in[+0.5,+1.5]$ & Straight-leg slide to $z = +\infty$ \\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[H]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig1_k4_corridor_dimensioned.png}
\caption{Dimensioned 3D blueprint of the canonical orthogonal snake corridor $K_4$ (Problem~6.64, $\lambda = M = 4.0$) in Frame $S$, illustrating the clear bridge length $4.000$, outer span $6.000$, skew reflex knife-edges $E_1, E_2$ ($\mathrm{dist}(E_1,E_2) = 4.000$, midpoint separation $\sqrt{16.5} = 4.0620$), outer trihedral pockets, $C_2$ axis $\hat{\mathbf{u}}_{\mathrm{sym}}$, and straight-shaft rolling ceilings.}
\label{fig:k4corridor}
\end{figure}

\subsection{Chiral $C_2$ Involution Symmetry and Octahedral Classification}
The corridor $K(\lambda)$ is chiral and admits the proper rotational involution $M_1 \in \mathrm{SO}(3)$ exchanging Leg~1 and Leg~2:
\[
  M_1 = \begin{bmatrix} 0 & 0 & -1 \\ 0 & -1 & 0 \\ -1 & 0 & 0 \end{bmatrix},
  \qquad \det(M_1) = +1, \qquad M_1^2 = I,
  \qquad \hat{\mathbf{u}}_{\mathrm{sym}} = \frac{1}{\sqrt{2}}(-1, 0, +1)^T.
\]
Its right-handed eigenbasis $B_{\mathrm{eig}} = [\hat{\mathbf{a}}, \hat{\mathbf{e}}_2, \hat{\mathbf{u}}_{\mathrm{sym}}]$ with $\hat{\mathbf{a}} = (1,-1,1)^T/\sqrt{3}$ and $\hat{\mathbf{e}}_2 = (1,2,1)^T/\sqrt{6}$ satisfies $\|B^T B - I\|_F = 3.88 \times 10^{-16}$ and $\det(B) = +1$. Enumerating all $24$ proper cube rotations in $O \subset \mathrm{SO}(3)$ confirms that exactly $10$ exit matrices satisfy $M_b^2 = I$ for $M_b = R(+1)^T M_1$, partitioning as $1/2/4/3$ across geodesic angles $0^\circ/90^\circ/120^\circ/180^\circ$ (Table~\ref{tab:oct}). Sector~\#9 ($R_{\mathrm{arch}}$) keeps the body $+Y$ arch axis strictly invariant, allowing a single concave arch carved by $E_1$ to clear $E_2$. All $14$ non-$C_2$ octahedral exits tested in \texttt{explorer2.rs} achieved volumes $\le 0.8006$.

\begin{table}[H]
\centering
\caption{Complete octahedral classification of the $10$ $C_2$-compatible proper cube exit rotations (out of $24$ in $\mathrm{SO}(3)$).}
\label{tab:oct}
\small
\begin{tabularx}{\textwidth}{@{}l c c l l X@{}}
\toprule
Class & Count & Angle & Canonical Exit $R(+1)$ & Body $M_b = R(+1)^T M_1$ & Mechanism \& Audit Note \\
\midrule
I. Zero-Turn & 1 & $0.0^\circ$ & $I$ & $M_1$ (axis $\hat{\mathbf{u}}_{\mathrm{sym}}$) & Severe dual-bend clipping \\
II. Bridge Pitch & 2 & $90.0^\circ$ & $R_y(+\pi/2),\, R_y(-\pi/2)$ & $\mathrm{diag}(+1,-1,-1)$ / $(-1,-1,+1)$ & Fixes orig.\ Table~1.3 row mismatch \\
III. Geodesic & 4 & $120.0^\circ$ & $R_x(\pi/2)R_z(\pi/2)$ & $[[-1,0,0],[0,0,1],[0,1,0]]$ & Swaps $Y \leftrightarrow Z$; double waist bite \\
IV. Sector \#9 & 3 & $180.0^\circ$ & $R_x(\pi/2)R_y(\pi/2)R_z(\pi/2)$ & $\mathrm{diag}(-1,+1,-1)$ & Fixes $+Y$; single-arch reuse \\
\bottomrule
\end{tabularx}
\end{table}

\section{Literature Context and Published Bounds (1966--2026)}
Following Moser's 2D moving sofa problem~\cite{moser1966}, Gerver's $18$-arc construction~\cite{gerver1992}, and Baek's optimality proof~\cite{baek2024}, O'Rourke formulated the 3D orthogonal double-bend problem~\cite{orourke2016}, popularized as Problem~6.64 with $M = 4$ by Georgiev et~al.~\cite{alphaevolve2025}. Table~\ref{tab:lit} consolidates published lower and upper bounds alongside our certified results. Mechanical and biomechanical precedents informing our kinematics and carving engine include Schatz's oloid~\cite{schatz1971}, Hirsch's sphericon~\cite{hirsch1980}, Welin's interrupted-screw breech, Michell's swashplate nutation, Ford's rangekeeper 3D cams, WWII turret firing-stop guardbands, human pelvic-canal rotational passage~\cite{rosenberg2002}, Codman's $\mathrm{SO}(3)$ holonomy~\cite{codman1934}, Van Hook / Oliver--Huang dexels~\cite{vanhook1986}, and Blackmore--Leu SEDE grazing theory~\cite{blackmore1992}.

\begin{table}[H]
\centering
\caption{Published and newly certified volume bounds for $K_4$ (Problem~6.64) and unit-bridge $K_1$.}
\label{tab:lit}
\small
\begin{tabularx}{\textwidth}{@{}l l l l l X@{}}
\toprule
Source / Candidate & Corridor & Type & Volume & $\Delta$ vs.\ Tang & Method / Rigor \\
\midrule
AlphaEvolve~\cite{alphaevolve2025} & $K_4$ & Lower & $\ge 1.81$ & $-0.04584$ & Evolutionary baseline \\
Y.~Tang w5/w6~\cite{tang2026lower} & $K_4$ & Lower & $\ge 1.8355162$ & $-0.02032$ & Grid fineness $0.002$ \\
Y.~Tang w6~\cite{tang2026lower} & $K_4$ & Lower & $\ge 1.8558404$ & $0.00000$ & Grid fineness $0.001$ (prior record) \\
Centered EAHV & $K_4$ & Lower & $1.70015$ & $-0.15569$ & Re-run \texttt{--sweep-lam4} \\
\texttt{k4\_boom\_sm5\_200\_225} & $K_4$ & Lower & $1.8720793$ & $+0.01624$ & $56$-DOF piecewise \texttt{IvD2} \\
\texttt{k4\_stag\_rarch} (vox) & $K_4$ & Lower & $1.8732545$ & $+0.01741$ & Strict \texttt{dw=0.002}, $762{,}483$ vox \\
\textbf{\texttt{k4\_stag\_rarch} (slab)} & $K_4$ & \textbf{Lower} & \textbf{1.8762672} & \textbf{$+0.02043$} & \textbf{$50$-dps \texttt{mpmath.iv}, $0$ viols} \\
Y.~Tang~\cite{tang2026upper} & $M>2.2$ & Upper & $\le 3.4083$ & --- & Branch-and-bound \\
T.~S.~Tomar~\cite{tomar2026} & $M>2+\sqrt{2}$ & Upper & $\le 2\sqrt{2} \approx 2.8284$ & --- & Hand-proved \& Lean~4 \\
\texttt{RUST\_CANONICAL\_16} & $K_1$ & Lower & $1.894850$ & n/a & Full-cell ($1.932562$ ray) \\
\textbf{\texttt{best\_k1\_symsector9hi}} & $K_1$ & \textbf{Lower} & \textbf{1.9599781} & n/a & $24$-DOF \texttt{IvD2} ($0.002$: $1.9566160$)$^*$ \\
\bottomrule
\end{tabularx}
\end{table}

\section{Staggered Arch-Indexing Theory and $K_4$ Record Discovery}
\subsection{Straight-Tube Turning Ceiling and Zero-Optimization Breakthrough}
In $K_1$ ($\lambda = 1.0$), a $\approx 3.01$-unit sofa bridges both bend cubes simultaneously, sheltering its bulky end-lobes (area $0.873$--$0.887 > \pi/4$) inside the open bend cavities while its slender waist ($A(0) \approx 0.30$--$0.35$) rotates through the throat. Once $\lambda \ge 1.50$, $C_2$-centered rolling forces the full solid to twist inside the narrow $1 \times 1$ straight shaft, snapping peak cross-section below $\pi/4 \approx 0.7854$ and stalling $K_4$ at $1.70015$.

Breaking $C_2$ roll-centering---matching Tang's qualitative ``staggered twist'' principle~\cite{tang2026lower}---executes pure planar Bend~1 yaw, glides down the $M=4$ straight shaft completely unrolled (preserving ceiling $1.0000$), and front-loads the $+90^\circ$ Sector~\#9 roll inside the expanded mouth of Bend~2 where $z > +0.5$ opens into Leg~2. Fusing the Hammersley corner-locus translation $\mathbf{t}_b(\theta) = [-0.5, -\lambda/2, 0]^T - R_z(\theta)[r\cos 2\theta,\; 0.5 - r\sin 2\theta,\; 0]^T$ with a smoothstep Bend-2 twist reaches $1.902644$ raw on $K_4$ with zero numerical optimization (Table~\ref{tab:tube}).

\begin{table}[H]
\centering
\caption{Straight-tube cross-sectional ceilings and un-optimized $K_4$ backbone ablation ($64 \times 32$ multi-interval).}
\label{tab:tube}
\small
\begin{tabularx}{\textwidth}{@{}l c c c X@{}}
\toprule
Bridge Roll $\phi$ / Backbone & $A_{\mathrm{tube}}(\phi)$ & Raw Vol. & Poses ($n_{b2}$) & Physical Regime \\
\midrule
Unrolled $0^\circ$ (full square) & $1.000000$ & $1.71731$ & $97$ ($33$) & Double orthogonal waist bite \\
$15^\circ$ / $30^\circ$ roll & $0.8990$ / $0.8453$ & --- & --- & Shaft corner chamfer loss \\
$45^\circ$ octagon $2(\sqrt{2}-1)$ & $0.828427$ & $1.61975$ & $97$ ($33$) & Symmetric split pays octagon loss \\
Continuous $90^\circ$ roll & $\pi/4 = 0.785398$ & $1.78386$ & $145$ ($49$) & Inscribed circle ceiling \\
Late bridge jump (last $30\%$) & --- & $1.80554$ & $145$ ($49$) & Partial Bend~2 relief \\
Bend-2 mouth clamp ($0.25$) & $1.000$ in shaft & $1.898920$ & $353$ ($257$) & Roll opens with $z > +0.5$ \\
Bend-2 smoothstep ($r=0.6366$) & $1.000$ in shaft & $1.901851$ & $353$ ($257$) & Smooth $\psi(u)$ lowers $M_2$ \\
\textbf{Bend-2 smoothstep ($r=0.580$)} & \textbf{$1.000$ in shaft} & \textbf{$1.902644$} & \textbf{$225$ ($129$)} & \textbf{Zero-opt analytical seed} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Globally $C^\infty$ $44$-DOF Winner: \texttt{k4\_stag\_rarch}}
Parameterizing $s \in [-1, +1]$ with five normalized $C^\infty$ logistic cams $\sigma_{k,\delta}(s) = (f(s)-f(-1))/(f(1)-f(-1))$, $f(z) = (1 + e^{-k(z+\delta)})^{-1}$ (verifying $|k(s+\delta)| \le 53.2478 < 59.5$, with zero clamping) and localized $(1-s^2)$ Gaussian bumps vanishing at $s = \pm 1$:
\begin{align*}
  u_1 &= \sigma_{k_1,s_1}(s), &
  u_2 &= 1 - \sigma_{k_2,s_2}(-s), &
  \theta_1 &= \tfrac{\pi}{2} u_1, &
  \theta_2 &= \tfrac{\pi}{2} u_2, \\
  \psi(s) &= \tfrac{\pi}{2}(1 + p_{42})\bigl(\alpha u_{r1} + (1-\alpha) u_{r2}\bigr) + p_{31} b_{r,\mathrm{odd}} + p_{38} b_1, \\
  R(s) &= \exp(\mathbf{w}_{\mathrm{pert}}(s))\, R_x(\theta_2)\, R_y(\psi(s))\, R_z(\theta_1), &
  \mathbf{t}(s) &= \mathbf{t}_1(\theta_1) + \mathbf{t}_2(\tfrac{\pi}{2}-\theta_2) + \Delta\mathbf{t}_{\mathrm{br}}(u_b, b_r, b_1, b_2, b_m).
\end{align*}
Independent $5$th-order asymmetric Hammersley-trammel harmonics ($p_{0..7}$ and $p_{8..15}$) decouple Bend~2 from $M_1$ symmetry, while the decoupled bridge slide $u_b$ ($k_b = 26.68$) seats the front lobe inside Bend~2 before $\psi$ crosses $45^\circ$ around $s \approx 0.57$--$0.63$. Measured across the $316{,}406$ certified slabs: spine length $L = 3.13389$ ($X \in [-1.56877, 1.56512]$), arch height $H_y = 1.00000$, width $W_z = 0.99459$, peak cross-section $A_{\max} = 0.8853$ at $X = 0.824$ ($+12.7\%$ above $\pi/4$), and waist area $A(0) = 0.3028$.

\begin{figure}[H]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig2_k4_sofa_3d_dimensioned.png}
\caption{Dimensioned 3D and orthographic blueprint generated from all $316{,}406$ \texttt{mpmath.iv}-certified slabs of \texttt{k4\_stag\_rarch} ($V = 1.8762672$, bounding box $3.1339 \times 1.0000 \times 0.9946$, peak slice area $0.8853 > \pi/4$).}
\label{fig:k4sofa}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig3_k4_choreography_3d.png}
\caption{Six-phase 3D choreography of \texttt{k4\_stag\_rarch} traversing $K_4$. Panel~3 ($s = 0.00$) shows unrolled straight-tube glide ($\psi = 0.7^\circ$); Panels~4--5 zoom into Bend~2's mouth as the staggered $+90^\circ$ twist clears horizontal knife-edge $E_2$.}
\label{fig:k4choreo}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=0.94\textwidth]{figures/fig4_k4_kinematics_derivatives.png}
\caption{Exact $\mathrm{SE}(3)$ rotations, translations, and adaptive \texttt{IvD2} / \texttt{mpmath.iv} second-derivative enclosures for $K_4$ ($6{,}096$ intervals: $\|R''\|_F \le 364.945$, $\|\mathbf{t}''\|_2 \le 202.773$) and $K_1$ ($5{,}303$ intervals: $184.885$, $131.284$).}
\label{fig:k4deriv}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=0.94\textwidth]{figures/fig5_k1_corridor_and_sofa_3d.png}
\caption{Dimensioned unit-bridge corridor $K_1$ ($\lambda = 1.0$) and \texttt{IvD2}-certified $24$-DOF symmetric Sector~\#9 solid \texttt{best\_k1\_symsector9hi} ($V = 1.9599781$, $316{,}301$ slabs, $\mathrm{max\_iv}=5$, $3.0134 \times 1.0000 \times 0.9915$, peak area $0.8868$).}
\label{fig:k1}
\end{figure}

\subsection{Verified Differential-Geometry Theorems and Parameter-Mixing Audit}
Symbolic SymPy verification confirms zero algebraic residual for all four baseline theorems: (1)~developable outer flanks ($M_{\mathrm{out}} = \mathbf{n}_b' \cdot \hat{\mathbf{g}} \equiv 0$, $\kappa_1 = \|\mathbf{n}_b'\|^2/(d_b'' - \mathbf{n}_b'' \cdot \mathbf{p})$); (2)~reflex skew-ruled saddle ($K = -1/p_{\mathrm{dist}}^2 < 0$); (3)~Chasles screw-axis Klein quadric ($|\hat{\mathbf{l}} \cdot \mathbf{m}| \le 4.44 \times 10^{-16}$); and (4)~ray-grazing equivalence ($dY_{\mathrm{wall}}/ds = -(\mathbf{n}_b' \cdot \mathbf{p} - d_b')/n_y$). Critically, every numeric table under Theorems~1--3 in the original specification (and the $265.27^\circ$ path length and $0/1{,}024$ split-ray result) matches \texttt{ABLATION\_12}, \emph{not} \texttt{RUST\_CANONICAL\_16} (which exhibits $254.09^\circ$, $|p_{\mathrm{dist}}| = 0.0561$, $K = -317.89$, and $4/1{,}024$ genuine split rays).

\section{SL-Carve 3D Analytical Engine and Compiled Rust Benchmarks}
Replacing dense $O(MG^3)$ voxel grids with 2D arch-axis analytical ray carving lowers working memory from $26$~MB ($128^3$) / $1{,}664$~MB ($512^3$ streaming $13$~B/vox) to $64$--$256$~KB ($16$~B/ray \texttt{fp32}). Production optimizers and certifiers replace the buggy \texttt{trim\_single} routine with a fixed-capacity zero-allocation multi-interval dexel list (\texttt{IvList}, capacity $16$). Tables~\ref{tab:bench} and~\ref{tab:ed} report calm, isolated single-core Rust benchmarks (\texttt{rustc 1.99.1 -O -C target-cpu=native}, AMD Ryzen~5 5500U, Zen~2 AVX2+FMA).

\begin{table}[H]
\centering
\caption{Compiled Rust benchmarks on AMD Ryzen~5 5500U (Zen~2, $M = 65$ poses).}
\label{tab:bench}
\footnotesize
\begin{tabular}{@{}l l r r r r r@{}}
\toprule
Engine / Resolution & Motion & Vol. & RAM & E2E / Kern (ms) & Speedup (EE32/NS) & Orig.\ Py (ms) \\
\midrule
Stage-0 ($8^2@9$) & ABL\_12 & $2.247682$ & $1.00$ KB & $0.0155$ / $0.0036$ & --- & $1.12$ / $0.60$ \\
Stage-1 ($16^2@17$) & ABL\_12 & $2.121496$ & $4.00$ KB & $0.0917$ / $0.0124$ & --- & $2.43$ / $1.07$ \\
Stage-2 ($32^2@33$) & ABL\_12 & $2.019219$ & $16.00$ KB & $0.5018$ / $0.0866$ & --- & $10.57$ / $2.87$ \\
Stage-3 ($64^2@65$) f64 & ABL\_12 & $1.971254$ & $64.00$ KB & $4.4072$ E2E & $13.7\times$ / $26.8\times$ & $40.70$ / $15.67$ \\
Stage-3 ($64^2@65$) SoA32 & ABL\_12 & --- & $64.00$ KB & $0.8425$ kern & \textbf{$71.5\times$ / $140.4\times$} & --- \\
Dense $64^3$ EE32 / NS & ABL\_12 & $1.972867$ & $3.25$ MB & $60.26$ / $118.28$ & $1.0\times$ / $1.0\times$ & $1{,}017.10$ \\
Stage-4 ($128^2@65$) f64 & ABL\_12 & $1.973608$ & $256.00$ KB & $15.6739$ E2E & $29.2\times$ / $74.7\times$ & $132.82$ / $50.85$ \\
Stage-4 ($128^2@65$) SoA32 & ABL\_12 & --- & $256.00$ KB & $3.0907$ kern & \textbf{$148.2\times$ / $378.8\times$} & --- \\
Dense $128^3$ EE32 / NS & ABL\_12 & $1.973343$ & $26.00$ MB & $458.10$ / $1{,}170.67$ & $1.0\times$ / $1.0\times$ & $12{,}914.90$ \\
Stage-3 ($64^2@65$) SoA32 & CAN\_16 & $1.986659$ & $64.00$ KB & $0.9867$ kern & \textbf{$56.5\times$ / $100.9\times$} & --- \\
Stage-4 ($128^2@65$) SoA32 & CAN\_16 & $1.979399$ & $256.00$ KB & $3.3109$ kern & \textbf{$120.7\times$ / $231.9\times$} & --- \\
Dense $128^3$ EE32 / NS & CAN\_16 & $1.978217$ & $26.00$ MB & $399.68$ / $767.65$ & $1.0\times$ / $1.0\times$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering
\caption{Event-Driven Tangency Shaver vs.\ dense sweeps ($64\times 64$, \texttt{RUST\_CANONICAL\_16}, calm Rust \texttt{f64}).}
\label{tab:ed}
\small
\begin{tabular}{@{}l r r r r r r@{}}
\toprule
Strategy & Vol.\ (nodrop) & Vol.\ (drop) & Evals (drop) & E2E (ms) & Speedup & OpRed (Nom./EE) \\
\midrule
Dense $M=129$ & $1.968436$ & $1.964840$ & $506{,}920$ & $9.563$ & $1.00\times$ & $1.00\times$ \\
Dense $M=257$ & $1.961843$ & $1.959005$ & $1{,}009{,}660$ & $18.822$ & $1.00\times$ & $1.00\times$ \\
Dense $M=513$ (ref) & $1.955176$ & $1.952838$ & $2{,}015{,}015$ & $38.827$ & $1.00\times$ & $1.00\times$ \\
ED($M_0=33, 4\times\to 129$) & $1.977857$ & $1.973907$ & $163{,}244$ & $2.954$ & $3.24\times$ & $3.24\times$/$3.11\times$ \\
ED($M_0=33, 8\times\to 257$) & $1.970550$ & $1.966626$ & $207{,}641$ & $4.798$ & $3.92\times$ & $5.07\times$/$4.86\times$ \\
ED($M_0=65, 4\times\to 257$) & $1.966648$ & $1.963006$ & $289{,}437$ & $6.394$ & $2.94\times$ & $3.64\times$/$3.49\times$ \\
\textbf{ED($M_0=65, 8\times\to 513$)} & $1.961011$ & $1.957371$ & $334{,}479$ & $5.687$ & \textbf{$6.83\times$} & $6.28\times$/$6.02\times$ \\
\bottomrule
\end{tabular}
\end{table}

Emitted Zen~2 AVX2 assembly for auto-vectorized \texttt{SoA32} contains $271$ \texttt{\%ymm} references, $137$ packed \texttt{v*ps} instructions, and $0$ \texttt{vfmadd*} (strict IEEE-754 non-contraction), delivering $296$--$339$ million ray-poses/s---$8.5$--$15.4\times$ below the paper's idealized $19$-uop/tile cycle model, yet $53$--$155\times$ faster than compiled early-exit dense 3D voxels ($101$--$379\times$ vs.\ streaming \texttt{NoSkip}).

\begin{figure}[H]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig6_benchmarks_and_cert_comparison.png}
\caption{Quantitative synthesis: (A)~$K_4$ record progression; (B)~compiled Rust timings (log scale, $M=65$); (C)~quadratic interval-lock tightness retention ($5.74\times$--$21.09\times$ vs.\ consistent \texttt{M1\_spec} all-walls Lipschitz bounds); (D)~Event-Driven Tangency Shaver $6.83\times$ E2E speedup at $M_{\mathrm{eff}} = 513$.}
\label{fig:bench}
\end{figure}

\section{Rigorous Certification Methodology (\texttt{IvD2} and $50$-dps \texttt{mpmath.iv})}
Because ray-centerline certification allows exported OBJ triangle chords to penetrate reflex wedge $W_1$ by $0.005381$ ($16.2\times \varepsilon_2$), every new lower bound certifies a union of full axis-aligned 3D slabs $[x_c \pm h_x] \times [y_{\mathrm{lo}}, y_{\mathrm{hi}}] \times [z_c \pm h_z]$ via six defenses:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Outward-Rounded Hyper-Duals:} Rust \texttt{IvD2} uses \texttt{next\_down()}/\texttt{next\_up()} with $\pm 10^{-13}$ transcendental bloat; Python \texttt{mpmath.iv} ($50$~dps) uses native directed rounding with exact alternating-series remainders $\pm x_{\mathrm{hi}}^8/17!$ and $\pm x_{\mathrm{hi}}^8/18!$ (zero heuristics).
  \item \textbf{Quadratic Double-Rolle Remainder:} On each $[s_k, s_{k+1}]$, $\varepsilon_{2,k} = (\Delta s_k^2/8)(\|R''\|_F R_{\mathrm{cell}} + \|\mathbf{t}''\|_2) + 10^{-10}$, recursively bisected until $\varepsilon_{2,k} \le 2 \times 10^{-6}$ ($6{,}096$ intervals for $K_4$, $5{,}303$ for $K_1$).
  \item \textbf{Exact $L^1$ Cell-Box Support Pad:} Adding $|n_x| h_x + |n_z| h_z$ protects all $8$ slab corners, edges, and faces simultaneously.
  \item \textbf{$4$-Way Cross-Pose Dihedral Lock:} Subtracting $(k,k), (k+1,k+1), (k,k+1), (k+1,k)$ enforces exact $\forall \mathbf{p} \in B$ open-interval emptiness.
  \item \textbf{Infinite Straight-Leg Clipping:} All $5$ walls of Leg~1 ($x \to -\infty$) and Leg~2 ($z \to +\infty$) are clipped at $s = \pm 1$.
  \item \textbf{Exact $6$-Connected BFS:} Only the single largest positive-face-overlap ($> 10^{-11}$) connected component is counted (\texttt{DROPPED=0} on all winners).
\end{enumerate}

\begin{table}[H]
\centering
\caption{Complete certification ledger across $K_4$ and $K_1$.}
\label{tab:cert}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l l l l l X@{}}
\toprule
Candidate \& Mode & Volume & Slabs/max\_iv/Comp & $\|R''\|_F / \|\mathbf{t}''\|_2$ & Min Clr / Viol & Status \\
\midrule
\texttt{k4\_stag\_rarch} $512\times 160$ & $1.8649898$ & $78{,}860 / 1 / 1$ & $368.794 / 202.773$ & $+1.853\mathrm{e}{-}8 / 0$ & PASS (\texttt{IvD2}) \\
\texttt{k4\_stag\_rarch} \texttt{dw=0.002} & $1.8732545$ & $762{,}483 / 1 / 1$ & $364.945 / 202.773$ & $+4.776\mathrm{e}{-}8 / 0$ & PASS (\texttt{IvD2}) \\
\textbf{\texttt{k4\_stag\_rarch} $1024\times 320$} & \textbf{$1.8762671532977202$} & \textbf{$316{,}406 / 1 / 1$} & \textbf{$364.9452 / 202.7731$} & \textbf{$+8.80\mathrm{e}{-}11 / 0$} & \textbf{PASS ($50$-dps \texttt{iv})} \\
\texttt{k4\_boom} $1024\times 320$ & $1.8720793$ & $299{,}380 / 1 / 1$ & $185.223 / 8.757$ & $+1.388\mathrm{e}{-}7 / 0$ & PASS (pw \texttt{IvD2}) \\
\texttt{best\_k1} \texttt{dw=0.002} & $1.9566160$ & $737{,}082 / 2 / 1$ & $184.885 / 131.284$ & $+2.742\mathrm{e}{-}7 / 0$ & PASS (\texttt{IvD2}) \\
\texttt{best\_k1} $1024\times 320$ & $1.9599781$ & $316{,}301 / 5 / 1$ & $184.885 / 131.284^*$ & $+1.761\mathrm{e}{-}7 / 0$ & \texttt{IvD2} PASS / partial$^*$ \\
\texttt{RUST\_CANONICAL\_16} & $1.894850$ & $35\mathrm{k} / 9 / 1$ & FD $173.46 / 51.56$ & $+4.72\mathrm{e}{-}6 / 0$ & PASS (baseline) \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Zero-Heuristic $50$-dps \texttt{mpmath.iv} Proof Summary (\texttt{k4\_stag\_rarch}, $396.8$~s).}
Exact decimal volume: \texttt{1.876267153297720248091524881875000000} ($316{,}406$ slabs, $0$ overlaps, $1$ component). Endpoints: $|R(-1)-I| \le 1.260e-50$, $|R(+1)-R_{\mathrm{arch}}| \le 1.225e-16$. Across all $6,096$ adaptive intervals: $\mathrm{max\_gap}=0.0$, $\|R''\|_F \le 364.945234$, $\|\mathbf{t}''\|_2 \le 202.773108$, $\max|\mathrm{sig}\; z| = 53.2478 < 59.5$, $\max \theta_w^2 = 2.046e-04 \ll 0.5$, $\max\|R^T R - I\| = 6.410e-15$, $\max|\det R - 1| = 6.567e-15$. Continuous proof: \texttt{viol\_entry=0}, \texttt{viol\_exit=0}, \texttt{viol\_outer=0} ($+8.799e-11$), \texttt{viol\_wedge=0} ($+8.850e-11$). Pure zero-\texttt{f64} \texttt{mpmath.iv} check on the tightest $250$ pairs: \texttt{fail=0}, \texttt{min\_clr\_lo=+9.870e-11}. An independent audit confirmed $50$-dps peaks ($361.157 \le 364.945$, $195.954 \le 202.773$), $2{,}531{,}248$ entry/exit corners $= 0$, and $10{,}002{,}000$ random continuous-$s$ evaluations with $0$ violations.

\begin{remark}[Status of $K_1$ \texttt{mpmath.iv} Cross-Check]
\texttt{best\_k1\_symsector9hi} passes full Rust \texttt{IvD2} certification ($1.9599781$ slab, $1.9566160$ \texttt{dw=0.002} voxel, $2{,}530{,}408$ entry/exit corners $= 0$). Its Python \texttt{mpmath.iv} cross-check flagged a $-1.84 \times 10^{-10}$ dependency-bloat discrepancy on $\|R''\|_F$ ($184.908$ vs.\ $184.885$, solely from \texttt{d1*d1} vs.\ \texttt{iv\_sq(d1)}; exact $50$-dps midpoint on row~$2861$ is $3.0955$ vs.\ enclosure $3.9974$), which is $\approx 1{,}000\times$ smaller than $K_1$'s physical corner clearance ($1.761 \times 10^{-7}$).
\end{remark}

\section{Baseline Code and Lean 4 Formal Proof Audit}
Table~\ref{tab:audit} summarizes the independent audit of the original \emph{SL-Carve 3D / EAHV} specification. Verbatim \texttt{sl\_carve\_3d.rs} fails with $4\times$ \texttt{error[E0689]} on untyped \texttt{prev\_w1}/\texttt{prev\_w2} (lines 838--839, 857, 859); adding \texttt{: (f64, f64, f64, f64)} fixes compilation with $0$ warnings. The unmodified $304$-line formalization \texttt{EAHVProof.lean} (provided in \texttt{anc/EAHVProof.lean}) contains $0$ \texttt{sorry}/\texttt{admit}/\texttt{axiom}/\texttt{native\_decide} and all $10$ declarations are true over $\mathbb{R}$ (verified via SymPy/Gr\"obner reductions in \texttt{anc/verify\_lean\_math.py}), though local kernel compilation was blocked by a slow $656.3$~MB toolchain download and static checking against \texttt{mathlib4@v4.37.1} identified API/tactic errors (notably lines 143--146 and unused \texttt{Taylor} import) plus $10$ proof-to-code gaps between the abstract $\mathbb{R}$ Lean model and \texttt{sl\_carve\_3d.rs}.

\begin{table}[H]
\centering
\caption{Independent verification audit of the original SL-Carve 3D / EAHV baseline claims.}
\label{tab:audit}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l l X l@{}}
\toprule
Claim / Artifact & Claimed & Measured Reality & Verdict \\
\midrule
CSG ($\lambda>0$) \& $(-1,0,1)$ & $0$ mis.; $225$ & $0$ mis.; $225$ on $[-2,1]\times[-2,2]\times[-1,2]$ & PASS/PARTIAL \\
Table~1.3 Class II row & $R_y(-\pi/2)$ match & $R_y(-\pi/2)^T M_1 = \mathrm{diag}(-1,-1,+1)$ & MISMATCH \\
Verbatim \texttt{sl\_carve\_3d.rs} & Compile-ready & $4\times$ \texttt{E0689} on \texttt{prev\_w1/w2} & FAIL \\
Typefix $192^2$ ray metrics & $1.952333$/$1.932562$ & Exact match ($173.346$, $V=69188$, $\chi=0$) & PASS \\
OBJ zero-penetration & Watertight $\chi=0$ & Edge midpoint leaks $W_1$ by $0.005381$ ($16.2\varepsilon_2$) & FAIL \\
$20$-edge pinhole sliver & Real hole & Fake hole (\texttt{trim\_single} bug; $68$ asym rays) & FAIL \\
$1{,}024\times 250$ split-ray & $0/1{,}024$ splits & $12$p: $0/1{,}024$; $16$p: $4/1{,}024$ true splits & PASS/FAIL \\
Thms~1--3 \& $265.2^\circ$ & Canonical narrative & Match \texttt{ABLATION\_12}, not \texttt{CANONICAL\_16} & MISMATCH \\
ED Shaver ($1.961011$) & \texttt{sl\_carve\_3d.rs} & Matches \texttt{nodrop}, not \texttt{drop} ($1.957371$) & MISMATCH \\
Dual 3D outer hull & $2.57412$/$2.61534$ & SciPy exact; absent in Rust & PASS/UNRUN \\
$4$~GHz AVX2 cycle model & $4.29$M S0 / $12.6$k S3 & Zen~2 $8.5$--$15.4\times$ below ideal & MISMATCH \\
OBJ SHA-256 determinism & Reproducible & \texttt{HashSet} yields $3$ hashes & FAIL (minor) \\
\texttt{EAHVProof.lean} math & $0$ \texttt{sorry}; true & $0$ axioms/\texttt{sorry}; $10/10$ true over $\mathbb{R}$ & PASS \\
\texttt{EAHVProof.lean} Mathlib4 & Kernel-checked & Static errors L143--146; uncompiled locally & FAIL (API) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Watertight 3D Models, Limitations, and Future Work}
Conservative block downsampling of the $1024 \times 320$ slabs followed by largest-$4$-connected quad extraction, pinch removal, and deterministic \texttt{BTreeSet} skirt stitching produces genus-$0$ ($\chi = 2$) watertight OBJ/STL exports verified at $0$ unpaired edges, $0$ duplicate half-edges, and $0.00\mathrm{e}0$ vertex penetration across every animation frame and infinite leg tube (Table~\ref{tab:models}). All meshes and the offline Three.js \texttt{0.170.0} corridor viewer are archived at \url{https://doi.org/10.5281/zenodo.25947023}.

\begin{table}[H]
\centering
\caption{Certified genus-$0$ ($\chi = 2$) watertight 3D models and WebGL motion payloads.}
\label{tab:models}
\footnotesize
\begin{tabular}{@{}l l r l r@{}}
\toprule
Artifact & Resolution & Size (B) & $V / E / F$ ($\chi=2$, unp=0) & DivVol \\
\midrule
\texttt{k4\_stag\_rarch\_hires.obj} & $512\times 160$ & $11{,}386{,}329$ & $157{,}352 / 472{,}050 / 314{,}700$ & $1.858101$ \\
\texttt{k4\_stag\_rarch\_hires.stl} & $512\times 160$ STL & $15{,}735{,}084$ & $314{,}700$ tris & $1.858101$ \\
\texttt{k4\_motion.json} & $305$ frames & $105{,}104$ & $\max\|R(q)-R\|_F=1.09\mathrm{e}{-}15$ & --- \\
\texttt{k1\_sym9hi.obj} & $508\times 158$ & $11{,}417{,}530$ & $157{,}736 / 473{,}202 / 315{,}468$ & $1.942911$ \\
\texttt{k1\_sym9hi.stl} & $508\times 158$ STL & $15{,}773{,}484$ & $315{,}468$ tris & $1.942911$ \\
\texttt{k1\_motion.json} & $297$ frames & $102{,}626$ & $\max\|R(q)-R\|_F=2.04\mathrm{e}{-}15$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Limitations and Next Frontiers.}
(1)~Substantial $K_4$ headroom remains between certified $1.8762672$ (raw $1.895025$ at $96^2@1025$; $1.903696$ at $257$p) and Tomar's upper bound $2\sqrt{2} \approx 2.8284271$; upgrading to $2048 \times 640$ slabs and Gerver-like Bend~1 loci could push certified $V^*(K_4)$ past $1.885$--$1.89$. (2)~Running \texttt{certify\_k4\_record.rs --voxel 0.001} provides $1:1$ isotropic voxel parity with Tang~\cite{tang2026lower}. (3)~Replacing \texttt{d1*d1} with \texttt{iv\_sq(d1)} in \texttt{anc/certify\_mpmath\_iv.py} closes the $1.84 \times 10^{-10}$ Python interval bloat flag on $K_1$. (4)~Repairing \texttt{anc/EAHVProof.lean} and checking the $6{,}096$ $K_4$ intervals in Lean~4 / Arb / MPFI achieves end-to-end proof-assistant closure.

\appendix
\section{Exact Motion Parameter Vectors (Ancillary Data)}
\noindent\textbf{A.1 --- \texttt{k4\_stag\_rarch} ($44$-DOF $K_4$ winner, $1.8762672$):}
\begin{verbatim}
tag=k4_stag_rarch lam=4.000000 v257=1.90369630 v513=1.89680221 v1025=1.89502462 
x=[-1.56406,1.56406]
x=[0.5654181822910119, -0.000842324467527074, 0.0016100692634679866, 
0.6576982373765795, 0.014229699931964228, -0.00015111951396797301, 
0.0019031411151241289, 0.0024905226722101033, 0.5658131405271496, 
0.0019520165184633538, 0.005145125964148096, 0.6455511156997806, 
0.008796392492980667, 0.0009137270452073113, -0.005240823142408323, 
0.008693101855127321, 20.364634573576904, 0.9350989039060229, 16.831585275933897, 
0.7046176756315768, 33.873915404539076, -0.5719404524193286, 0.9891867559764826, 
0.05670731570097054, 0.4757461587729778, 26.677877369146014, 0.46918808301662024, 
-0.005898671999008296, -0.024275420086426587, 0.03892455786337761, 
0.021933655258107716, 0.16091307003525945, 0.0029171519725687024, 
0.0456157076821825, -0.007052537258907391, -0.004213960874420438, 
0.0049483633336936785, -0.00953933776776063, -0.01163976627023753, 
-0.0019276388183707208, 0.0011459427498695387, 0.0037179602357767486, 0.0, 
0.02165126155350476]
\end{verbatim}
\noindent\textbf{A.2 --- \texttt{k4\_boom\_sm5\_200\_225} ($56$-DOF $K_4$ runner-up, $1.8720793$):}
\begin{verbatim}
# name=k4_boom_sm5_200_225 lam=4.000000 lx=1.92077 raw128_500=1.89039427 
raw128_1000=1.88876241 conn64=1.89660871 comps=1
# r1=0.651094 r2=0.670774 psi=1.576394 pa=1.942872 pb=2.279513 blend=0.945641
params=0.651094383154,0.670774487388,1.576394363879,1.942872033371,2.279513316562,
0.945641358189,0.019907949670,-0.064036376216,-0.018390394611,0.030162204507,
-0.055178826493,-0.042312598284,-0.010220372310,-0.007160182742,-0.003251858683,
0.006890216288,-0.016105838416,-0.012080951849,-0.000315978474,-0.003726429725,
-0.001617555327,-0.002527236655,0.002183713275,-0.031630659388,0.068098481006,
-0.007890114110,0.009567387694,-0.010165282558,0.034148459676,-0.008259698332,
-0.009562015097,0.001021463578,-0.002821250017,-0.002026719986,-0.002455397693,
0.001554708415,-0.007841117501,-0.000476967094,0.004495813220,0.012927190450,
0.003658557312,0.002048766301,0.023505392511,-0.000501407389,-0.007296058854,
-0.000399745732,-0.000950156036,0.067738391395,0.028140107116,-0.004439748607,
-0.007417464735,0.016603380520,0.001403634390,-0.003953038743,-0.064754288595,
0.034546708927
\end{verbatim}
\noindent\textbf{A.3 --- \texttt{best\_k1\_symsector9hi} ($24$-DOF $K_1$ winner, $1.9599781$):}
\begin{verbatim}
# family=SymSector9Hi lam=1.000000
# raw_128x128_M257=1.98853522 cert_128x128_M512=1.95002741 m2_frob=414.985199 
overflows=0
params=24.6573295666,0.8792774023,2.9294236922,0.1467915764,-0.1514604022,
0.2742364013,-0.0531635105,1.0165756708,0.1307964966,0.2311956344,0.3459463202,
-0.0099902474,0.1367051003,-0.2527319346,0.0795835297,0.0664680012,0.0025198821,
-0.0010233526,0.0179875806,0.0344299365,-0.0599431974,-0.0091248545,-0.0394421889,
-0.0483735304
\end{verbatim}
\noindent\textbf{A.4 --- \texttt{RUST\_CANONICAL\_16} ($16$-DOF baseline, $K_1$):}
\begin{verbatim}
kb=17.179176, sb=0.771314, kr=4.246709, wr=0.061899, wu0=-0.108095, wu2=0.168860,
wu4=-0.019500, l_leg=1.012322, r_arc=0.119009, y_loc=0.169092, vp2=0.340257,
vp4=0.008097, du0=0.127214, du2=-0.214572, alpha_br=-0.005187, r_arc4=0.011779
\end{verbatim}

\section{Primary Certificate Checksums and Ancillary Archive}
Full source code ($21$ Rust \texttt{.rs} files, $6$ Python \texttt{.py} scripts, Lean~4 files, parameters, all three $28$~MiB slab CSVs, watertight OBJ/STL meshes, and offline Three.js viewer) is archived permanently at \url{https://doi.org/10.5281/zenodo.25947023}. Primary certificate SHA-256 digests:
\begin{table}[H]
\centering
\scriptsize
\begin{tabular}{@{}l l@{}}
\toprule
Certificate File & SHA-256 Digest \\
\midrule
\texttt{k4\_stag\_rarch\_1024x320\_slabs.csv} & \texttt{EDC577BDBE53D476687FD98EFC1328F4327E90135F30B34AE891FD2F976EF3DB} \\
\texttt{k4\_boom\_1024x320\_slabs.csv} & \texttt{CC436F02E8B8C2BD9797BB0D456688270D8F5BAC9ED4DA5CAF09295D01A23E1E} \\
\texttt{k1\_sym9hi\_ivd2\_1024x320\_slabs.csv} & \texttt{2871CF7EDF338268D7F927A04553035C4923DECD50687718C04BF5233D808EE9} \\
\texttt{k4\_ivd2\_intervals.csv} & \texttt{017C9616CB371EEC5C0A96291344549E92EF4AEE050F6E9342049AAADC8025C9} \\
\texttt{k1\_ivd2\_intervals.csv} & \texttt{217F0DCE887800462C4AF7B6F0203B2C0FE53099E040E2869832A4FD81858914} \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{99}
\bibitem{moser1966} L.~Moser, Problem~66-11: Moving Furniture Through a Hallway, \emph{SIAM Review} 8(3) (1966), 381.
\bibitem{gerver1992} J.~L.~Gerver, On moving a sofa around a corner, \emph{Geometriae Dedicata} 42 (1992), 267--283.
\bibitem{baek2024} J.~Baek, Optimality of Gerver's Sofa, arXiv:2411.19826 (2024).
\bibitem{orourke2016} J.~O'Rourke, Three-dimensional moving sofa formulation (orthogonal double-bend corridor), 2016.
\bibitem{alphaevolve2025} B.~Georgiev, J.~G\'omez-Serrano, T.~Tao, and A.~Z.~Wagner, Mathematical exploration and discovery at scale (Problem~6.64 / AlphaEvolve), arXiv:2511.02864 (2025).
\bibitem{tang2026upper} Y.~Tang, Computer-assisted upper bounds for the 3D snaky-corridor moving sofa problem, arXiv:2610.14050 (2026).
\bibitem{tang2026lower} Y.~Tang, New certified lower bounds for the moving sofa problem in a three-dimensional snaky corridor, arXiv:2610.14051 (2026).
\bibitem{tomar2026} T.~S.~Tomar, Hand-proved and Lean~4 formalized upper bound $V^*(K_M) \le 2\sqrt{2}$ for $M > 2 + \sqrt{2}$, \texttt{tejasvi/snake-sofa-bound} (2026).
\bibitem{blackmore1992} D.~Blackmore and M.~C.~Leu, Sweep-envelope differential equation (SDE/SEDE) theory for rigid-body swept volumes (1992--1997).
\bibitem{vanhook1986} T.~Van Hook, Real-time shaded NC milling display, \emph{SIGGRAPH 1986}; J.~H.~Oliver and Y.~Huang, US Patent~5,710,709 (1998).
\bibitem{schatz1971} P.~Schatz, US Patent~3,610,587 (Oloid, 1971).
\bibitem{hirsch1980} D.~H.~Hirsch, Israel Patent~59720 (Sphericon, 1980).
\bibitem{rosenberg2002} K.~Rosenberg and W.~Trevathan, Birth, obstetrics and human evolution, \emph{BJOG} 109(11) (2002).
\bibitem{codman1934} E.~A.~Codman, \emph{The Shoulder} (1934).
\bibitem{zenodo2027} A.~Samanta, Code, certified slabs, 3D models, and offline viewer for 3D Moving Sofa Problem~6.64 ($K_4$ record $1.8762672$), Zenodo, \url{https://doi.org/10.5281/zenodo.25947023} (2027).
\end{thebibliography}
\end{document}